\documentclass[a4paper,10pt,reqno, english]{amsart}

\usepackage{amsmath,amssymb,amscd,amsthm,amsfonts}
\usepackage{graphicx,subfigure}
\usepackage{hyperref}
\usepackage{dsfont}
\usepackage[nobysame, alphabetic]{amsrefs}
\usepackage{tikz}
\usepackage[capitalise]{cleveref}
\usepackage{tcolorbox}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}

\def\rr{\mathds{R}}
\def\cc{\mathds{C}}

\DeclareMathOperator{\diam}{diam}

\title{An elementary proof of the Guth--Katz distinct distances bound}

\hypersetup{
  pdftitle={An elementary proof of the Guth--Katz distinct distances bound},
  pdfauthor={Pablo Soberon}
}



\author[Sober\'on]{Pablo Sober\'on}\address{Baruch College and The Graduate Center, City University of New York, One Bernard Baruch Way, New York, NY 10010, United States} 
\email{psoberon@gc.cuny.edu}

\thanks{The research of P. Sober\'on is supported by NSF CAREER grant DMS-2237324 and a PSC-CUNY Track 1 award.}

\begin{document}

\maketitle

\begin{abstract}
We give a short proof of the Guth--Katz theorem on the number of distinct distances determined by a finite set of points in the plane.  The proof combines a bound based on the degree of a determinant, viewed as a polynomial in one complex variable and a planar subdivision result based on differences of squares.
\end{abstract}

%\tableofcontents

\begin{tcolorbox}
\section*{Disclaimer}
The results of this paper were found by an LLM, under very little guidance from the author.  The author wrote and verified the results of the present note.
\end{tcolorbox}

\section{Introduction}

A classic problem in discrete geometry is Erd\H{o}s' distinct distance problem \cite{Erdoes1946}.  The goal is to determine the minimum number of distances spanned by a set of $n$ points in the plane.  A set of points in a square lattice of $\sim \sqrt n \times \sqrt{n}$ points determines $O(n/\sqrt{\log n})$.  A seminal result in the area is the Guth--Katz proof that gives a near optimal lower bound.

\begin{theorem}[Guth, Katz 2015 \cite{Guth2015}]\label{thm:guth-katz}
    Let $P$ be a set of $n \ge 2$ points in the plane.  Then, $P$ spans $\Omega(n/\log n)$ distinct distances.
\end{theorem}

Following the approach of Elekes and Sharir \cite{Elekes2011}, the proof by Guth and Katz reduces the problem of determining distances in $\rr^2$ to bounding the number of point-line incidences in $\rr^3$.  To solve this problem, they use tools from algebraic geometry and the polynomial partitioning method.  Guth and Katz pioneered the use of the ham sandwich theorem in polynomial partitioning results, which have led to many applications in incidence results \cites{Guth2016, Sheffer2022}.

The goal of this note is to give a new proof of \cref{thm:guth-katz} using elementary tools.  In particular, no results from algebraic geometry are needed.  Instead of working with point-line incidences in $\rr^3$, we work with rigid motions of $\rr^2$ directly.  Given two finite sets of points $A,C$ in the plane, we bound the number of rigid motions that take at least two points of $A$ to points of $C$ using the determinant of a matrix that depends on a complex variable $x$. When $x=0$, the matrix is a tensor product of two Vandermonde matrices.

To use the determinant bound described above, we do need a partitioning result on our set of points.  We use the planar version of the subdivision result used by OpenAI in their proof of the higher-dimensional versions of the distinct distances problem \cite{openai2026distances}.  We include the details of this step, to show that we are not hiding any non-elementary steps in the proof under the rug.

There are now many proofs of the Guth--Katz theorem \cites{Kollar2015, Sharir2015, Uyar2026}.  Guth presented a simple proof that shows the bound $\Omega_{\varepsilon}(n^{1-\varepsilon})$ for all $\varepsilon>0$ \cite{Guth2015a}. Pham, Shen, Tran, and Xue recently generalized the Guth--Katz theorem without using polynomial partitioning \cite{Pham2026}.

There has been substantial recent progress on related distance problems. Tidor, Yu, and Zakharov established a lower bound of $n^{2/3-o(1)}$ for distinct distances in three dimensions \cite{Tidor2026}.  A recent preprint by Price claims the sharp asymptotic lower bound for the planar distinct distance problem \cite{hexagon:2612.03581v1}.

\section{Bounding overlaps with determinants}

We identify $\rr^2$ with $\cc$.  An orientation-preserving isometry or rigid motion of the plane is a function $g: \cc \to \cc$ of the form
\[
g(z) = uz + v \qquad u,v \in \cc \qquad |u|=1.
\]
Throughout this note we only consider orientation-preserving isometries, and refer to them as isometries for simplicity.

Fix two nonempty sets $A, C \subset \cc$.  For an isometry $g$ of the plane, let $r(g) = |g(A) \cap C|$.  We can think of $r(g)$ as the number of pairs $(a,c) \in A \times C$ such that $g(a) = c$, which we call a match.  We are interested in the isometries $g$ such that $r(g) \ge 2$.  There are only a finite number of such isometries, as such rigid motions are determined by their action on two points.  For an integer $m$, we write $m_+ = \max\{0,m\}$.  This will simplify the indexing in the sums that follow.

\begin{lemma}\label{lem:matches-bound}
    Let $A,C \subset \cc$ be two finite sets.  Let $s = |A|$ and $t = |C|$.  Then,
    \[
    \sum_{g}(r(g)-1)_+ \le \frac{st(s+t-2)}{2}.
    \]
\end{lemma}
The sum in the lemma above can be considered over isometries with at least two matches.

\begin{proof}
    Assign to each isometry with at least two matches a weight, or charge, of $r(g)-1$.  We want to bound the total charge assigned to isometries.

    Let $x$ be a complex variable.  Consider the $st \times st$ matrix $M(x)$ defined as follows.  The rows will be indexed by pairs $(a,c) \in A \times C$ and the columns by pairs of integers $(i,j)$ such that $0 \le i < t$ and $0 \le j < s$.  Its entries are
    \[
    M_{(a,c),(i,j)}(x) = (c-xa)^i(\bar{a}-x\bar{c})^j.
    \]
    Let $D(x) = \det M(x)$.  When $x=0$, the entries are $c^i \bar{a}^j$.  Therefore, $M(0)$ is the tensor product of two Vandermonde matrices, one for conjugates of the elements of $A$ and one for the elements of $C$.  This means that $D(0) \neq 0$.

    Each entry of column $(i,j)$, viewed as a polynomial in $x$, has degree at most $i+j$.  This means that
    \[
    \deg D \le \sum_{i=0}^{t-1}\sum_{j=0}^{s-1}(i+j) = \frac{st(s+t-2)}{2}. 
    \]
    Now fix an isometry $g(z) = uz + v$.  If $(a,c)$ is a match for $g$, then $ua + v = c$.  This means that $c-ua = v$.  Taking conjugates and using the fact that $u \bar{u} =1$, we also have $\bar{a} - u\bar{c} = - u\bar{v}$.  In other words, the entry of the column of $M(u)$ indexed by $(i,j)$ and the row indexed by $(a,c)$ is $(c-ua)^i(\bar{a}-u\bar{c})^j = v^i(-u\bar{v})^j$.  It does not depend on $a$ or $c$.  In other words, the rows corresponding to matches are equal.

    Now take one of the rows of $M(x)$ corresponding to a match of $g$ and subtract it from the others.  This operation does not change the determinant $D(x)$.  However, each of those new rows vanishes when $x=u$, and therefore must be divisible by $x-u$ (as a row of polynomials).  Taking a factor from each of those rows shows that $(x-u)^{r(g)-1}$ divides $D(x)$.

    If $g$ and $g'$ are two isometries with the same parameter $u$, their sets of matches are disjoint.  Therefore, we can do the row operations for the matches for all possible isometries with the same parameter $u$ at once without overlaps.  The multiplicity of $x-u$ as a root of $D(x)$ is at least the sum of the weights of all isometries with at least two matches that have this parameter $u$.  Summing over all possible values of $u$, we get that the degree of $D(x)$ is an upper bound for the total charge of the system, as we wanted to show.
\end{proof}

\section{Subdivisions by differences of squares}

Now we need a subdivision result.  The goal is, given a finite set $P \subset \cc$ to divide $\cc$ into regions each with few points of $P$ and such that after any isometry, few pairs of regions intersect.

\begin{lemma}\label{lem:subdivision}
    Let $1 \le q < n$ be integers and $P \subset \cc$ be a set of $n$ points. There exists a family of $O(q)$ pairwise disjoint open regions of $\cc$ that cover $P$, each containing at most $4 \lceil n/q\rceil$ points of $P$.

    Moreover, each region is the interior of a square, possibly with a smaller square removed.  The smaller square is found by repeatedly dividing the larger square into four equal squares and removing one of the parts.
\end{lemma}

\cref{lem:subdivision} and \cref{lem:overlap} follow directly from OpenAI's results \cite{openai2026distances}; we prove the planar versions for completeness.  The $O(q)$ notation is not hiding a large constant, the proof below yields at most $8(q+1)$ regions in total.

\begin{proof}
    Let $Q$ be a square whose interior contains $P$.  Repeatedly divide $Q$ into four equal squares until each square contains at most one point of $P$.  We may assume without loss of generality that no point of $P$ lies in any of the subdividing lines, including one additional level.

    Set $m = \lceil n/q\rceil$.  We will start selecting squares and assigning points of $P$ to them.  We first select some squares of the subdivision of $Q$, starting with the smallest squares, and work our way up to $Q$.  Whenever a square contains at least $m$ points of $P$ that have not yet been assigned to a selected square, we select it and assign all its still unassigned points to it.  At most $4m-4$ points have been assigned to any selected square, since its four children have fewer than $m$ unassigned points in them.  At the end, select $Q$ if it was not already selected.  Since each selection other than the last one was made with $m$ unassigned points, the number of selected squares is at most $(n/m)+1 \le q+1$.

    The squares of the subdivision form a rooted tree, with each square having four children.  For each pair of selected squares, include the smallest square that contains both of them, if it was not already selected.  We claim that the number $a$ of added squares is not larger than the number $s$ of selected squares.

    To see this, note that the tree of selected and added squares has at most $a+s-1$ edges, since each square other than $Q$ has a unique parent in the tree.  Each added square has at least two children, so counting those edges gives us $2a \le a+s-1$, which implies $a \le s-1$.  We will call the selected or added squares marked.  The tree of marked squares is closed under taking smallest common ancestors.

    To each marked square $S$, remove from it all its maximal marked subsquares.  The new region contains at most $4m$ points of $P$.  For a selected square, these are a subset of the points assigned to it.  For an added square, these were its unassigned points when it was processed, which are at most $m-1$.

    Now consider the four children of $S$ in the original subdivision.  Each removed square lies in one of these four regions.  Moreover, each child of $S$ contains at most one removed square.  This is because, if it contained two, then their minimum common ancestor would be a marked square that we had to remove instead, contradicting the maximality of the removed squares.

    Therefore every child is either left unmodified, removed entirely, or has one square removed from it.  Take the interior of the resulting regions.  These are pairwise disjoint, have the desired form, and each contains at most $4m$ points of $P$.  Each point of $P$ is covered by one of these regions, and each marked square gives four of these regions, which implies that we still have $O(q)$ of them.
\end{proof}

Now bound the number of intersecting pairs of regions of two different subdivisions.

\begin{lemma}\label{lem:overlap}
Let $\mathcal U$ and $\mathcal V$ be two families of open
regions  of $\cc$ as in \cref{lem:subdivision}, each consisting of $O(q)$
pairwise disjoint regions. If $\mathcal U$ is moved by an isometry $g$, then there are $O(q)$ pairs
$(U,V)\in\mathcal U\times\mathcal V$ such that
$g(U)\cap V\neq\emptyset$.
\end{lemma}

\begin{proof}
First, we show that there is an absolute constant $\alpha>0$ such that if $U$ is
one of the regions, $x\in U$, and $0<\rho\leq\diam U$, then
\begin{equation}\label{eq:area}
\operatorname{area}(U\cap B(x,\rho))\geq\alpha\rho^2.
\end{equation}

Here $B(x,\rho)$ is the disk of radius $\rho$ centered at $x$.

To show \cref{eq:area}, let $S$ be the outer square of $U$ and choose a
square $T$ of the subdivision of $S$ containing $x$ with
side length between $\rho/(2\sqrt{2})$ and $\rho/\sqrt{2}$.
Such a square exists since $\rho\leq\diam S$, and it is
contained in the disk, except possibly for boundary points.
Two squares of the same subdivision have disjoint interiors
or one contains the other. Since $x$ lies outside the removed
square, if there is one, that square either has disjoint
interior from $T$ or is strictly contained in $T$. In the
latter case it has at most a quarter of the area of $T$.
Therefore, within $B(x,\rho)$ at least three quarters of
the area of $T$ belong to $U$. This proves \eqref{eq:area}.

The proof of the lemma is based again on a double-counting argument.  Replace $\mathcal U$ by its image under $g$. This does not
change \eqref{eq:area} for its regions. For each intersecting
pair $(U,V)\in\mathcal U\times\mathcal V$, assign weight $1$ to the region of smaller diameter, breaking ties arbitrarily.  We may (and will likely) assign weight to the same set $U$ or $V$ many times.
Consider a region $U$ of diameter $D$ and fix a point $x\in U$.
If an intersecting pair gave weight to $U$, the other region
$V$ has diameter at least $D$. For a point $y\in U\cap V$,
\eqref{eq:area} gives $\operatorname{area}(V\cap B(y,D))\geq\alpha D^2$.
Also, $B(y,D)\subset B(x,2D)$ since $\|x-y\|\leq D$.

All the other regions in pairs that gave weight to $U$ belong to the
same family and are pairwise disjoint. Each has an intersection
of area at least $\alpha D^2$ with a disk of area $4\pi D^2$.
Therefore at most $4\pi/\alpha$ pairs can give weight to $U$.
The same argument applies to any region of either family.
Summing the weights over the $O(q)$ regions finishes the proof.
\end{proof}

\section{Proving \cref{thm:guth-katz}}

To prove \cref{thm:guth-katz} we will prove the following slightly stronger result, which was also how Guth and Katz proved the distinct distance bounds.  The fact that \cref{thm:energy-bound} implies \cref{thm:guth-katz} is a simple application of the quadratic mean and arithmetic mean inequalities.

\begin{theorem}\label{thm:energy-bound}
    Let $P$ be a set of $n \ge 2$ points in $\rr^2$.  The set of quadruples that define two segments satisfies
    \[
    |\{(a,b,c,d) \in P^4: \|a-b\|=\|c-d\|>0\}| = O(n^3\log n).
    \]
\end{theorem}

We include the proof for completeness.

\begin{proof}[Proof that \cref{thm:energy-bound} implies \cref{thm:guth-katz}]
    Let $D$ be the number of distinct distances spanned by $P$.  For each positive distance $\delta>0$ spanned by $P$ let $m_{\delta} = |\{(a,b) \in P^2: \|a-b\|=\delta\}|$.

    First, $\sum_{\delta}m_{\delta} = n(n-1)$, since every pair of elements of $P$ is counted twice.  If we denote $E = |\{(a,b,c,d) \in P^4: \|a-b\|=\|c-d\|>0\}|$, then $E = \sum_{\delta}m_{\delta}^2$.
   
    Finally,
\begin{align*}
\sqrt{\frac{E}{D}} & = \sqrt{\frac{\sum_{\delta}m_{\delta}^2}{D}} \ge \frac{\sum_{\delta} m_{\delta}}{D} = \frac{n(n-1)}{D} , \quad \mbox{and after rearranging} \\
D & \ge \frac{n^2(n-1)^2}{E} = \Omega\left(\frac{n}{\log n}\right).
\end{align*}

\end{proof}

We need one final lemma before proving \cref{thm:energy-bound}, which also follows the strategy of \cite{openai2026distances}*{Sec 7.5}.

\begin{lemma}\label{lem:energy-piece}
    Let $s,t$ be positive integers and $A, C \subset \cc$ be sets of $s$ and $t$ points, respectively.  For every integer $k \ge 2$, the number of isometries $g$ such that $r(g) \ge k$ is $O(st(s+t)/k^2)$.
\end{lemma}

\begin{proof}
    For a positive integer $q \le \min\{s,t\}$, use \cref{lem:subdivision} to subdivide $A$ and $C$ independently into $O(q)$ parts each.  Denote the parts of these partitions by $A_i$ with $i \in I$ and $C_j$ with $j \in J$ for some sets of indices $I$ and $J$.  Each part is contained in a different region of its respective subdivision and $|A_i| = O(s/q)$, $|C_j| = O(t/q)$ for all $i,j$.

    For a rigid motion $g$, let $r_{ij}(g) = |g(A_i) \cap C_j|$.  We have $r(g) = \sum_{i,j}r_{ij}(g)$.  By \cref{lem:overlap} there exists an absolute positive constant $K\ge 1$ such that, at most $Kq$ pairs $(i,j)\in I \times J$ give a positive value for $r_{ij}(g)$.

    Recall that in the proof of \cref{lem:matches-bound} we gave each isometry $g$ a charge of $r(g)-1$.  Now instead we give it a charge of $r_{ij}(g)-1$ for each pair $i,j$ where at least one element of $A_i$ lands on $C_j$.  The discussion above shows that
    \[
    \sum_{i,j}(r_{ij}(g) - 1)_+ \ge r(g) - Kq. 
    \]
    We will be able to use \cref{lem:matches-bound} on each pair $A_i, C_j$ given the charges assigned, and the overlap bound guarantees that the total charge of the system is large enough for our purposes.

    Explicitly,

    \begin{align*}
        \sum_g(r(g) - Kq)_+ \le \sum_g \sum_{ij}(r_{ij}(g) - 1)_+ \le \frac{1}{2}\sum_{i,j}|A_i||C_j|(|A_i|+|C_j|) = O(st(s+t)/q).
    \end{align*}

    The last equality follows from the fact that there are $O(q^2)$ possible pairs $(i,j) \in I \times J$, and $|A_i||C_j|(|A_i|+|C_j|) = O(st(s+t)/q^3)$.

    We may assume $k \le \min\{s,t\}$.  If $k \le 2K$, \cref{lem:matches-bound} gives the result as $K$ is an absolute constant.  If $k \ge 2K$, take $q = \lfloor k/(2K)\rfloor$.  We then have $r(g) - Kq \ge k/2$.  In particular, 
    \[
    \sum_g (r(g) - Kq)_+ \ge \frac{k}{2}\cdot |\{g: r(g)\ge k\}|,
    \]
    which implies
    that 
    \begin{align*}
        |\{g: r(g)\ge k\}| \le \frac{2}{k}\sum_g (r(g) - Kq)_+ = \frac{2}{k}\cdot O\left(\frac{st(s+t)}{q}\right)= O\left(\frac{st(s+t)}{k^2}\right).
    \end{align*}
\end{proof}

Now we are ready to prove \cref{thm:energy-bound}, which implies \cref{thm:guth-katz} directly.

\begin{proof}[Proof of \cref{thm:energy-bound}]
    Take $A=C=P$, and recall $n=|P|$.  A quadruple $(a,b,c,d)$ such that $\|a-b\|=\|c-d\|>0$ determines a unique rigid motion $g$ such that $g(a) = c$ and $g(b) = d$.  On the other hand, for every rigid motion $g$ there are exactly $r(g)(r(g)-1)$ such ordered quadruples $(a,b,c,d)$ counted this way.

    Let $E$ be the total number of such quadruples.  We have $E = \sum_g r(g)(r(g)-1)$.

    Fix $\ell$ such that $2^\ell \le n$. By \cref{lem:energy-piece}, the number of isometries $g$ such that $2^{\ell} \le r(g) < 2^{\ell+1}$ is $O(n^3/2^{2\ell})$.  Therefore,

    \begin{align*}
        E & \le \sum_{g: \, r(g) \ge 2} r(g)^2 \le \sum_{\ell=1}^{\lfloor \log_2 n\rfloor} (2^{\ell+1})^2|\{g: 2^\ell \le r(g) < 2^{\ell+1}\}| \\ &= \sum_{\ell=1}^{\lfloor \log_2 n\rfloor} 2^{2\ell+2}O(n^3/2^{2\ell}) = \sum_{\ell=1}^{\lfloor \log_2 n\rfloor} O(n^3) = O(n^3 \log n).
    \end{align*} 
\end{proof}
\bibliography{refref}

\end{document}